\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,shapes.misc,calc}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={A formalized proof that NSUBEXP is not contained in nonuniform NC\textonesuperior{}},pdfauthor={Yan Ru Pei},pdfkeywords={circuit lower bounds, nondeterministic time, NC\textonesuperior{}, formal verification, Lean, subset convolution}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\E}{\mathbb E}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\newcommand{\NS}{\mathsf{NSUBEXP}}
\newcommand{\NE}{\mathsf{NEXP}}
\newcommand{\NC}{\mathsf{NC}^{1}}
\newcommand{\NT}{\mathsf{NTIME}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\src}[2]{\href{https://github.com/PeaBrane/nsubexp-nc1-lean/blob/bf0c051b9846a73c44347ded245cbba829d8864d/#1}{#2}}
\newcommand{\front}[1]{\src{Front/#1.lean}{\texttt{#1}}}
\newcommand{\blocks}[1]{\src{Blocks/#1.lean}{\texttt{Blocks/#1}}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\bits}{\{0,1\}}
\newcommand{\abs}[1]{\lvert#1\rvert}
\title{A formalized proof that \(\NS\)\\is not contained in nonuniform \(\NC\)}
\author{Yan Ru Pei\\[.25em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 2026}
\begin{document}
\maketitle

\begin{abstract}
We give a Lean formalization of Kintali's separation of nondeterministic subexponential time from nonuniform \(\NC\). The proof constructs a faster verifier under a circuit upper bound for \(\NE\). A witness describes each wire of a succinct satisfiability test by products of functions that omit prescribed blocks of bits. We check all wire equations with a single integer sum of squares. Kintali's recursive subset convolution evaluates the sum, but a uniform verifier must also find the recursion and order its tape reads. We compile a circuit and its input requests together on a short part of each block, then evaluate all remaining assignments in parallel batches on a multitape machine. A separate delay argument preserves hard slices of one language while bringing it into every root-exponential time class.
\end{abstract}

\section{One language, two uniformity questions}\label{sec:intro}

Suppose that for each positive integer \(r\) we can exhibit a language decidable in nondeterministic time \(2^{n^{1/r}}\) that has no logarithmic-depth circuits. The language could change each time we increase \(r\). To separate the intersection of these time classes, we need to choose it once.

\begin{theorem}[Kintali {\cite[Theorem 1.2]{kintali}}, formalized in Lean]\label{thm:main}
There exists a binary language \(L\) such that
\[
 L\ \in\ \NS := \bigcap_{r=1}^{\infty}\NT\big(2^{\floor{n^{1/r}}}\big)
 \qquad\text{and}\qquad L\ \notin\ \NC
\]
where the circuit class is nonuniform.
\end{theorem}

Section~\ref{sec:delay} explains how to get the quantifiers in this order from one hard language in \(\NE\). Our padding test can wait arbitrarily long for evidence that a length is hard. The test uses only evidence about \emph{shorter} lengths. This leaves the first hard length for each circuit bound available for a restriction argument.

A second uniformity question arises in proving hardness in \(\NE\). We must turn a fast calculation for each input width into one fast machine. The calculation reads many entries of a guessed table in a particular order. Guessing an unchecked order could invalidate the verifier. Computing the order afresh for each small part of the table could exhaust its time budget. Sections~\ref{sec:source}--\ref{sec:compiler} explain how to generate the order and the arithmetic that consumes it together, with compilation cost independent of the number of parts.

\paragraph{Prior work and scope.}
Shiva Kintali gave the informal proof~\cite[Theorem~1.2]{kintali}. His Lemma~5.1 supplies the recursive product calculation. We also follow his use of batched tape access. His Section~9 varies the depth parameter with the time bound. The proof here keeps the depth coefficient fixed in the hierarchy argument and then uses delayed padding. We use the normal form of Anthropic's Note~161~\cite[Theorem~6.3]{shallow} and the time hierarchy, succinct reduction and circuit-witness theorems of CSLib Frontier~\cite{frontier}. Related results of JetBrains Research concern many-player protocols~\cite{jet3} and the stronger average-case question~\cite[Section~4]{jet4}. The present proof requires neither an average-case hypothesis nor a hardness amplification theorem.

This article expands the account in~\cite{vone}. It gives the mathematical construction behind the Lean proof~\cite{lean}, including the cost of producing a uniform algorithm from the combinatorial recursion. The formal result concerns the second separation in~\cite{kintali}. It makes no assertion about threshold circuits.

\subsection{Conventions}
We use binary strings throughout. In our time classes, a deterministic multitape machine verifies a binary witness. At bound \(T\), a member has a witness of length at most \(cT(n)+c\) accepted within that time, and no nonmember has such a witness. The machine and constant may depend on \(r\). The verifier may behave arbitrarily beyond these cutoffs.

To recover the bounded-branch convention in~\cite{kintali}, guess a bounded string and stop the simulation at the time cutoff. For each \(\varepsilon>0\), choosing \(1/r<\varepsilon\) absorbs polynomial simulation overhead into \(2^{n^\varepsilon}\). In the other direction a witness can encode the branch choices, again taking a smaller exponent first. We take \(\NE\) to be the union at bounds \(2^{n^a}\) over natural exponents \(a\).

In our circuit class, some constant integer \(c\) suffices at all large lengths \(n\) for size \(n^c\) and depth \(c\floor{\log_2 n}\). The gates compute arbitrary Boolean functions of at most two arguments. Bounded fan-in lets us count gates or wires up to a change of the polynomial bound. Each length may use its own circuit. Logs below are binary.
Throughout, a statement at all large lengths permits a finite exceptional set. The bound for a fixed machine includes constructing its clock. All truth tables are indexed by binary strings, and the depth of a Boolean function is the minimum depth of a circuit computing it.

\subsection{Where the saving comes from}
The hierarchy gives us a language decidable in nondeterministic time \(2^n\) that no machine running in time \(2^n/(n+1)^{e+1}\) can decide even eventually, for a certain fixed \(e\). Clause addresses in a succinct reduction have width \(p=n+O(\log n)\). We must save more than the loss from this increase in width. Two different counts matter.
\begin{itemize}
\item A factor omitting \(\ell\) bits has \(2^{p-\ell}\) entries. Even \(2^{K^2}\) such tables per block are affordable when \(K^2\ll\ell\).
\item To check their products, put \(K^2\) address bits into the summation index. There are then only \(2^{p-K^2}\) outputs to compute. The recursion must avoid a multiplicative cost exponential in the length of that index.
\end{itemize}
We take \(K\) of order \(p^{1/64}\) and \(\ell\) of order \(p/K\). Both counts then fit \(2^{n-\Theta(\log^2 n)}\) with room for any fixed polynomial overhead. The issue is how to achieve the second count when the factors arrive as bits on a tape.

\section{Delayed padding}\label{sec:delay}
Suppose one had a list of hard lengths for \(H\). Padding all of them by an increasing power could make the time small, yet a circuit for the padded language would give a circuit with a growing exponent for \(H\). We instead let an earlier failure of small circuits determine how much padding is required. The first failure at a new level will still be usable.

\begin{lemma}\label{lem:pad}
If \(H\in\NE\) and \(H\notin\NC\), then some \(L\in\NS\) lies outside \(\NC\).
\end{lemma}

\begin{proof}
Call \(m\ge2\) \emph{hard for \(i\)} if no circuit for the length-\(m\) slice of \(H\) has both size at most \(m^{i^2}\) and depth at most \(i^2\floor{\log m}\). There are arbitrarily large such \(m\) for each \(i\), by nonmembership. A machine can report hardness by a finite search. Compute the truth table of \(H\) by enumerating bounded witnesses and running its bounded verifier. Compare the table with the circuits within the two bounds. We impose no efficiency requirement on this reporter.

Write \(R_n(i,j)\) if the machine on \((i,j)\) has reported hardness by step \(n\). For \(m<n\) define
\begin{align}
 G(n,m)&\iff \forall i\le n\ \forall j<m,\quad R_n(i,j)\Longrightarrow m^i\le n,\label{eq:guard}\\
 L&=\{x1\,0^{n-m-1}:m=\abs{x}<n,\ G(n,m),\ x\in H\}.\notag
\end{align}
The final one in a padded word identifies the delimiter. The guard takes polynomial time in \(n\), since it simulates at most \((n+1)n\) computations for \(n\) steps and can cap powers at \(n+1\).

\emph{Every root bound.} Fix \(i\), a hard length \(j\) for \(i\) and its reporting time \(t\). Once \(n\ge\max(i,t,j^i)\), any passing payload has \(m^i\le n\). For \(m\le j\) this follows from the threshold itself. Otherwise the report appears in~\eqref{eq:guard}. This reasoning gives a threshold for every fixed \(i\) without having to compute thresholds in the verifier.

The padded verifier checks both the original witness length and the original acceptance deadline for \(H\), even when the padded clock allows more time. Parsing, testing the guard and verifying the payload give a time and witness bound \((n+2^{m^a}+2)^b\) for fixed positive integers \(a,b\), after increasing them if necessary. For each \(r\), take \(i=2ar\). Eventually \(m^a\le n^{1/(2r)}\) on passing payloads. The logarithm of the bound is then \(O(\log n+n^{1/(2r)})\), eventually below \(\floor{n^{1/r}}\). A constant covers the remaining lengths.

\emph{Enough hard slices.} Suppose \(L\) has circuit exponent \(c\) starting at length \(N\). Take \(k=N+2c+2\) and the \emph{first} \(m\) hard for \(k\). Set \(n=m^k\), so \(n\ge N\). The guard passes. Indeed \(i\le k\) gives \(m^i\le n\), while a report with \(i>k\) at \(j<m\) would imply that \(j\) was already hard for \(k\). This uses the strict inequality \(j<m\) in~\eqref{eq:guard}. We need no report yet about \(m\) itself.

Fixing the suffix of the length-\(n\) circuit to \(1\,0^{n-m-1}\) yields a circuit for \(H\) on \(m\) bits. The size fits \(m^{k^2}\), since \(n^c=m^{kc}\) and there is slack for constants. The depth fits \(k^2\floor{\log m}\) since \(\floor{k\log m}\le 2k\floor{\log m}\) and \(2c\le k\). This contradicts the choice of \(m\).
\end{proof}

\begin{corollary}\label{cor:equiv}
The existence of a language outside \(\NC\) in \(\NS\) is equivalent to its existence in \(\NE\).
\end{corollary}
\begin{proof}
For the converse to Lemma~\ref{lem:pad}, take \(r=1\).
\end{proof}

This reduction uses no algorithm for finding the next hard length efficiently. It works even if the computation certifying the hardness of \(m\) takes longer than the entire padded computation at \(m^k\).

\section{What a faster verifier would contradict}\label{sec:source}

\subsection{The machine and circuit conventions in the reduction}
Assume \(\NE\subseteq\NC\). We need the containment within the definitions of CSLib Frontier~\cite{frontier}. The following two comparisons explain why the direction of the inclusions suffices.

First, a binary Frontier language in \(\NE\) is in our \(\NE\). The Frontier verifier characterization guarantees, for each input, equivalence between membership and the existence of an accepting witness of length \(m\) for every \(m\) above a threshold. For an original bound \(2^{n^a}\) we can take the threshold \((c+1)2^{n^a}+c\) for a fixed \(c\). Our verifier rejects shorter witnesses, and completeness uses exactly the threshold length. Thus extra time for the simulation never licenses a witness outside the range of the equivalence. Number the control states of the verifier and keep each input position, work tape, head position and output. An instruction that skips a write copies the symbol currently under the head. An instruction writing a blank erases it. With the input head clamped at the two end positions these conventions give a step-by-step simulation, by induction on the number of steps. The witness and simulation bounds, including conversion of the paired input, fit a larger fixed exponential bound.

Second, an arbitrary binary gate can be replaced by its constant-size truth table in the Boolean basis of Frontier. Unfolding the output into a tree of depth \(O(\log n)\) gives polynomial size, even if all shared subcircuits are duplicated. The finitely many exceptional slices have fixed truth tables and fit enlarged constants in the Frontier definition. Thus the assumed containment gives the Frontier containment. We work in that model until the contradiction.

\subsection{A time gap and a succinct formula}
The following are the imported ingredients. It is important that the first two apply to the same binary language and that the third has a single polynomial for all its positive instances.
\begin{enumerate}
\item For a fixed \(e\) there is a binary language \(A\in\NT(2^n)\) that disagrees at arbitrarily large input lengths with every language in
\(\NT(\floor{2^n/(n+1)^{e+1}})\).
\item From \(x\) of length \(n\) a polynomial-time procedure constructs a circuit \(D_x\) describing a 3-CNF formula. A clause address yields three variable addresses and signs. The formula is satisfiable exactly when \(x\in A\). Both kinds of address have length at most
\[
 p=n+c\floor{\log(n+2)}
\]
for a fixed \(c\).
\item Under the assumed containment, every satisfiable instance in this family has a satisfying assignment computed by a circuit \(W\) of size at most \(s(n)\), for one polynomial \(s\). The witness theorem also bounds depth. The verifier only needs the size bound.
\end{enumerate}

Here the first assertion uses Frontier's fine nondeterministic exponential hierarchy, the second its quasilinear Cook--Levin reduction, and the third its \(\NC\) witness theorem for succinct formulas~\cite{frontier}. In particular, merely knowing that each formula has some assignment would give no bound on the circuit code to guess.

Guess \(W\) and construct a one-output circuit \(C\) on \(p\) bits. It ignores the extra address bits, decodes a clause and evaluates \(W\) on its three variables. It outputs one if the clause fails. Thus a correct guess gives a circuit that vanishes everywhere. Its size is \(\abs{D_x}+3\abs W+17\) in the library's gate count. The remaining challenge is to verify this universal condition. Simply running through the addresses already costs \(2^p\).

\subsection{A common bound for all wire functions}

Let
\[
 K=2^{\floor{(\log p)/64}},\qquad
 \ell=\floor{p/(2K)},\qquad U=2^{K^2}.
\]
Take \(K\) disjoint blocks \(B_i\) of length \(\ell\) in the first \(K\ell\) coordinates.

\begin{lemma}[Prescribed omissions]\label{lem:omit}
Fix \(d\). For all sufficiently large \(p\), every Boolean function of depth at most \(d\log p\) has the following representation on any prescribed disjoint blocks \(B_1,\ldots,B_K\). We have
\[
 f(z)=\sum_{j=1}^U\prod_{i=1}^K t_{ji}(z|_{\overline{B_i}}),
 \qquad t_{ji}\colon\bits^{p-|B_i|}\to\bits .
\]
The equality holds over the integers, and at most one product is one at any point.
\end{lemma}
\begin{proof}
Write \(k=\log K\). For large \(p\), \(K\le2p\le K^{129}\) and \(d\log p\le rk\) with \(r=129\lceil d\rceil\), taking \(d\ge1\). Unfold a formula and cut it every \(k\) levels from the top. A part sees at most \(2^k=K\) subformulas. At any cut there are at most \(K^r\) occurrences. Thus the formula has \(r\) layers with fan-in at most \(K\) and width at most \(K^A\) for \(A=r+129\). We allow affine combinations at the input to a layer over \(\mathbb F_2\), so linear substitutions on the original inputs preserve this description.

We use the following specialization of~\cite[Theorem~6.3]{shallow}. For fixed \(r,A\) there is an integer \(e'\ge1\) such that, for all large \(K\) and \(K\le 2p\le K^A\), there are \(K\) linear maps
\[
 V_i\colon\mathbb F_2^{2p}\to\mathbb F_2^\sigma,\qquad
 \sigma^{e'}K\le (2p)^{e'} .
\]
Every function of the indicated layered form on \(2p\) bits is a disjoint sum of at most \(2^{K^2}\) products of Boolean functions of these views, one factor per view. We use the case with no auxiliary inputs. In particular, the maps are chosen \emph{before} the layered function. Once \(K\ge 2^{e'}\), we have \(\sigma\le p\).

For each coordinate in \(B_i\), choose a column of a linear map \(E\colon\mathbb F_2^p\to\mathbb F_2^{2p}\) in \(\ker V_i\). For an unassigned coordinate use the entire space. Each choice is from a subspace of dimension at least \(p\), so we can avoid the span of all preceding columns. Disjointness of the blocks ensures that each column faces at most one constraint. Take a linear left inverse \(D\) of \(E\). Apply the normal form to \(f\circ D\) and substitute \(Ez\). Since \(V_i E\) vanishes on changes confined to \(B_i\), the resulting factor omits that block. The disjoint sum over \(\mathbb F_2\) is unchanged when read over the integers. Pad with zero products.
\end{proof}

\begin{lemma}[One threshold for the wires]\label{lem:wire}
Under the containment assumption, for any fixed polynomial witness budget, at all large widths every wire \(v\) of every checker within budget has true value
\begin{equation}\label{eq:wire}
 T_v(z)=\sum_{j=1}^{U}\prod_{i=1}^{K}t_{vji}(z|_{\overline{B_i}}),\qquad t_{vji}\in\{0,1\}\ \text{pointwise}.
\end{equation}
The products are disjoint for each wire.
\end{lemma}
\begin{proof}
All the checkers have size bounded by one polynomial in \(p\), since \(p\ge n\). Changing the designated output makes the same bound available for any wire. At width \(p\), choose a function of largest minimum depth among those with complexity at most this bound plus one. The extra gate ensures nonemptiness. The chosen slices form one language in \(\mathsf{P/poly}\).

Circuit evaluation is in polynomial time. Under the assumed containment it has logarithmic-depth circuits. Hardwiring descriptions into these circuits puts every \(\mathsf{P/poly}\) language in \(\NC\), since description length is polynomial. Apply this to the chosen language. Its depth coefficient now bounds all functions within budget, so one application of Lemma~\ref{lem:omit} gives the assertion.
\end{proof}

Choosing a worst slice is a nonuniform existence argument. The verifier below receives neither these functions nor the linear maps as advice.

\section{Verifying all addresses at once}\label{sec:residue}

The witness tape begins with the bounded circuit code, followed by the bits of~\eqref{eq:wire} ordered by wire, term, block and visible assignment. Even an incorrect guess determines integers \(0\le T_v(z)\le U\). We do not assume disjointness when checking the tape.

\begin{proposition}[Exact certificate]\label{prop:exact}
For every polynomial \(s\), there is a test for a witness circuit of size at most \(s(n)\) and accompanying tables that is sound on every instance. Under the containment assumption, some \(s\) makes it complete at all sufficiently large lengths. The arithmetic part of the test is a single equality in a residue ring.
\end{proposition}
\begin{proof}
Use one row per input, gate and designated output. The input residual is \(T_v(z)-z_v\), and an output residual is its wire value. At a gate let \(y\) be the claimed output and \(a,b\) the claimed arguments. The checker now uses just the Frontier basis. A constant gate with bit \(\beta\) contributes \(y-\beta\). The other residuals are
\[
 e_{\mathrm{AND}}=y-ab,\qquad e_{\mathrm{OR}}=y-a-b+ab,\qquad e_{\mathrm{NOT}}=y-1+a.
\]
Write \(h\) for the row count and \(e_r(z)\) for a row residual. The test is
\begin{equation}\label{eq:zero}
 \sum_{z\in\bits^p}\sum_{r=1}^h e_r(z)^2=0
 \pmod{2^{p+h+4K^2+4}}.
\end{equation}
Each residual has magnitude at most \(4U^2\). Thus the nonnegative integer on the left is at most \(2^p h(4U^2)^2\), strictly below the modulus since \(h<2^h\). A zero residue forces every equation to hold over the integers. Induction in gate order now identifies the purported values with the true trace, starting at the input equations. The output equations say \(C\) vanishes. Conversely, the true tables of a satisfying witness make every residual zero.

The use of a power of two gives fixed-width arithmetic throughout. This argument covers arbitrary table bits. The code decoder also handles malformed circuits, using a constantly true checker in the failure case. Such a checker cannot pass~\eqref{eq:zero}.
For completeness choose \(s\) by the circuit-witness theorem. For each large positive instance choose such a \(W\) and use Lemma~\ref{lem:wire} on its checker. For soundness the output equations imply that the decoded \(W\) satisfies every clause, which implies membership by the succinct reduction.
\end{proof}

\begin{remark}
A check modulo two could accept an incorrect trace in two ways. Two unit errors can cancel in the sum, and a single error of size two can vanish by itself. The modulus in~\eqref{eq:zero} is large enough for the \emph{whole sum}. Its bit length is polynomial, so the same verifier can use modular subtraction during the recursion.
\end{remark}

\paragraph{Moving bits into the term index.}
Sum the final \(K^2\) address bits inside each row, leaving \(2^{p-K^2}\) output points per row. These suffix bits are outside the blocks at sufficiently large widths. Each residual is a sum of four signed monomials with two atoms apiece, using constants and zero terms where needed. Squaring selects two monomials. Expanding four wire values by~\eqref{eq:wire} costs at most four indices of \(K^2\) bits each. A constant or a coordinate uses just one active index, with zero contributions elsewhere. The suffix and the monomial choices bring the term index to
\[
 a=K^2+4K^2+4=5K^2+4\le 6K^2
\]
for \(K\ge2\). Collect factors with the same omitted block. Assign each input coordinate to a factor whose block misses it, and place the sign in one factor. Fixing the remaining bits outside the blocks leaves a table of the form
\begin{equation}\label{eq:node}
 f(x)=\sum_{j=1}^{2^a}\prod_{i=1}^{K}g_{ji}(x),\qquad
 x=(x_1,\ldots,x_K),\quad x_i\in\bits^\ell,
\end{equation}
where \(g_{ji}\) ignores \(x_i\). Each factor needs at most four table queries and takes value \(0,1\) or \(-1\) before reduction modulo the power of two.

Expanding~\eqref{eq:node} separately at each point would cost an extra factor \(2^a\). That factor is larger than the saving \(2^{K^2}\) we just obtained. The next step computes all the points together.

\paragraph{An example of a factor request.}
For an AND gate the expansion contains two copies of \(-yab\), from the two orders of the cross term. For fixed indices \(j_y,j_a,j_b\) and fixed suffix, block \(i\) receives the product
\[
 t_{y j_y i}\,t_{a j_a i}\,t_{b j_b i}
\]
evaluated on the same visible projection of the address. One designated block also receives the minus sign. Both copies are retained. In the term \(a^2b^2\) the two occurrences of \(a\) choose their indices independently, as do the two occurrences of \(b\). Reusing one index would discard cross terms on a dishonest tape. This is why the count uses four full indices even though an AND gate has only two arguments.

\section{The recursive table calculation}\label{sec:recursion}

We give the recursion of Kintali~\cite[Lemma 5.1]{kintali} in the form used by the compiler. Work over a commutative ring. At a node with \(m\) words of \(b\) bits each, generalize~\eqref{eq:node} as follows. For each of the \(2^a\) terms \(j\) there is a set \(U_j\) of at least \(s\) positions such that factor \(i\) ignores those positions in word \(i\). The set may vary with \(j\), but is shared by all factors of that term. The invariant is
\begin{equation}\label{eq:room}
 s\ \ge\ 2^{14}m^{11}a,\qquad a\ge 1,\qquad m\text{ a power of two}.
\end{equation}
At the root every position of the designated word is omitted. We will shorten the words in Section~\ref{sec:compiler}, retaining enough positions for~\eqref{eq:room}.

\begin{lemma}[Cost of the recursion]\label{lem:rec}
Under~\eqref{eq:room} all \(M=2^{mb}\) outputs can be evaluated by a layered ring circuit with polynomial depth in \(mb\) and width at most \(12m^3 M\). Its inputs are products of at most \(m\) original factors, or zeros. There are at most \(m^3M\) such inputs. Their descriptions and the circuit depend only on the parameters and omission sets.
\end{lemma}

We prove the lemma in three steps. We first describe the arithmetic, then verify that each recursive call has enough omissions, and finally count the gates and factor requests. A time bound for finding the circuit will require an additional argument.

\subsection{The one-word case}

Identify a bit string with its set of ones. For a function \(g\) of one word use the differences
\[
 \widehat g(S)=\sum_{T\subseteq S}(-1)^{\abs S-\abs T}g(T).
\]
If \(S\) contains an ignored position, pairing subsets with and without that position gives zero. For term \(j\) we therefore need only the \(2^{b-\abs{U_j}}\) entries avoiding \(U_j\). Their total over all terms is at most \(2^a2^{b-s}\le 2^b\). Compute the differences on each visible cube, add coefficients with equal \(S\), then invert once by taking subset sums. A difference pass subtracts the entry with one coordinate removed from each entry containing it. Each coordinate is visited once. Replacing subtraction by addition and reversing the passes inverts the operation. This proves the leaf calculation with only a polynomial factor in \(b\) beyond the output size.

\subsection{Pairing and separating the indices}

Suppose \(m=2t\). Split off \(q=128(a+1)-1\) prefix bits from each word. Fix all prefixes except one. Its \(2^q\) values label a family \(\mathcal S\) of distinct subsets, called selectors, of a set \(\Omega\) of size \(q+1\). Choose a mask \(W_j\subseteq\Omega\) for each term such that
\begin{equation}\label{eq:masks}
 C\cap(W_k\setminus W_j)\ne\varnothing
 \quad\text{for }C\in\mathcal S,\quad j\ne k.
\end{equation}
We describe these choices below. Pair the words, storing each pair of suffixes in one word of length \(2(b-q)\). For each selector, an orientation bit at each suffix coordinate chooses which of the two stored bits goes to the left member of every pair. The other bit goes to the right. At fixed selector this decoding is a bijection on suffixes.

For a fixed tuple of paired words, let \(F_j(C)\) and \(G_j(C)\) be the products of the left and right factors after decoding with \(C\). We want \(\sum_j F_j(C)G_j(C)\) for all \(C\). Form two subset tables
\[
 P(A)=\sum_{\substack{j\le 2^a,\,D\in\mathcal S\\D\cap W_j=A}}F_j(D),
 \qquad
 Q(B)=\sum_{\substack{k\le 2^a,\,E\in\mathcal S\\E\setminus W_k=B}}G_k(E),
\]
where \(j,k\) range over the term indices. In the subset convolution
\[
 (P*Q)(C)=\sum_{A\sqcup B=C}P(A)Q(B),
\]
a contribution with \(j\ne k\) cannot occur. Indeed, an element of \(C\cap(W_k\setminus W_j)\) could belong to neither \(A\) nor \(B\). For \(j=k\) we must have \(A=C\cap W_j\) and \(B=C\setminus W_j\). If also \(D=E\), their union forces \(D=E=C\). The unwanted terms therefore sum to exactly
\begin{equation}\label{eq:correction}
 J(C)=\sum_j
 \sum_{\substack{D,E\in\mathcal S,\ D\ne E\\
 D\cap W_j=C\cap W_j\\ E\setminus W_j=C\setminus W_j}}
 F_j(D)G_j(E).
\end{equation}
Subtracting \(J(C)\) recovers the parent value. The masks force equality of the \emph{term indices}. The correction enforces equality of the \emph{selectors}. These are distinct tests.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \x/\label in {0/{Left at \(D\)},6.8/{Right at \(E\)}}{
 \node[font=\small\bfseries] at (\x+2,1.42){\label};
 \draw[line width=.65pt] (\x,0) rectangle ++(4,.86);
 \draw[line width=.65pt] (\x+2,0)--++(0,.86);
 \fill[black!15] (\x+.03,.03) rectangle ++(1.94,.8);
 \node at (\x+1,.43){\(u\)};
 \node at (\x+3,.43){\(v\)};
 \node at (\x+1,-.42){omitted};
 \node at (\x+3,-.42){visible};
}
\node at (1,1.04){\footnotesize left};
\node at (3,1.04){\footnotesize right};
\node at (7.8,1.04){\footnotesize right};
\node at (9.8,1.04){\footnotesize left};
\node at (5.4,.45){\(\times\)};
\end{tikzpicture}
\caption{One paired coordinate of a correction factor. The stored bits are \(u,v\). For selector \(D\) they decode in that order, and for \(E\) in reverse. At a position in the old omission set both displayed factors ignore \(u\). When the orientations agree they need not have a common omission.}\label{fig:swap}
\end{figure}

To compute the convolution, use ranked subset sums~\cite{rank}. For \(P_i(T)=\sum_{A\subseteq T,\,\abs A=i}P(A)\), and analogously for \(Q_i\), the expression is
\[
 \sum_{T\subseteq C}(-1)^{\abs C-\abs T}
 \sum_{i=0}^{\abs C} P_i(T)Q_{\abs C-i}(T).
\]
Inclusion--exclusion forces the union to be \(C\), and the total rank forces disjointness. The coordinate passes from the leaf calculation evaluate all these subset sums and inverses in \(2^{q+1}\poly(q+1)\) ring operations.

\subsection{Why the correction can recurse}

Both side tables have term exponent \(a+q\). The correction has exponent \(a+2q\), counting even rejected triples as zero. A side factor still omits at least \(s-q\) suffix positions, in the copies selected by its orientation. A correction factor multiplies a left factor for \(D\) with a right factor for \(E\). At positions where their orientation bits \emph{differ}, both factors omit the same copy. This explains why the restriction \(D\ne E\) in~\eqref{eq:correction} is useful.

For clarity, write the stored pair at a suffix coordinate as \((u,v)\). If \(D\) sends \(u\) left and \(E\) sends \(u\) right, varying \(u\) changes only an ignored bit in each of the two relevant factors. Figure~\ref{fig:swap} shows this case. In the opposite orientation the shared ignored bit is \(v\). The selected copy is independent of the pair number. This last fact keeps the omission set common to all factors within the new term.

Here are the finite choices used in the construction. For masks, greedily retain binary words of length \(64(a+1)\) at pairwise distance greater than a quarter of their length. Use one of two copies of each coordinate according to its bit. This gives masks on \(\Omega\) whose directed differences have at least \(16(a+1)\) elements. The fraction of subsets missing any directed difference is at most \(2^{2a-16(a+1)}<1/2\). Keep the first \(2^q\) admissible subsets.

For orientations, scan suffix words and require pairwise distance greater than a quarter on \emph{each} remaining omission set. A ball of radius \(\floor{u/4}\) on \(u\) positions occupies at most \(2^{-u/8}\) of the cube. For example, weighting a string of weight \(v\) by \(3^{-v}\) bounds the ball size by \(3^{u/4}(1+1/3)^u\). The same estimate supplies the mask words above. Here \(s-q\ge8(a+q)\), so fewer than \(2^q\) selected orientations, each tested on \(2^a\) sets, cannot exclude the entire cube. The selected orientations work for every fixing of the prefixes.

Thus all three children retain at least \(\floor{(s-q)/4}\) omissions. For equal selectors the rejected correction term is zero and can omit everything. The numerical step is
\[
 \floor{(s-q)/4}\ \ge\ 2^{14}t^{11}(a+2q).
\]
It follows from~\eqref{eq:room}, \(m=2t\) and \(q\le255a\). This reestablishes~\eqref{eq:room} at half the word count.

The same invariant controls the length of the enumerated words. In particular, an omission set of size \(s\) lies in a word of length \(b\), so \(a\le b\), and at a split \(q<b\). The number of bits in a child point is \(m(b-q)\le mb\).

\paragraph{Accounting for all outputs.}
Each of the \(2^{(m-1)q}\) prefix groups uses two complete subset tables and one selector table for each paired suffix tuple. Relative to \(M=2^{mb}\) parent points, the number of child points is
\[
 2^{(m-1)q}\big(2\cdot2^{q+1}+2^q\big)\,2^{t\cdot2(b-q)}=5M.
\]
There are \(\log K\) levels, and \(5^{\log K}\le K^3\). At a leaf the number of visible inputs is at most its number of outputs. Tracing one such input back to the root introduces at most two factors per level, hence at most \(K\) original factors. This bounds the number of factor records by \(K^4\) times the number of root points. It remains to generate them and use their replies within the clock.

\begin{proof}[Completion of the proof of Lemma~\ref{lem:rec}]
At height \(j\) above the leaves there are \(m=2^j\) words. The count \(5M\) includes every copy of a child, even when several copies share a description. The input bound follows by induction, since a leaf uses at most one visible entry per output on average and \(5^j\le m^3\). Multiplying the two lists of factors in a correction means concatenating them, so an input list has length at most \(2^j\).

A leaf can group equal subsets in a predetermined order and keep one slot per visible key. Each addition round doubles the stride within a group, skipping a partner outside the group. After \(b\) rounds the first slot contains the sum. Select it, or zero for an empty group. This uses at most \(2^b\) slots at each round, even when the group sizes vary. At a split, compute one pair of ranks at a time, preserving the two tables, the correction and an accumulator. On each tuple this requires at most six arrays of length \(2^{q+1}\), counting the two work arrays. Retain the correction at selector positions only. Since there are \(2^q\) outputs per tuple, the width is at most \(12M\). Over all levels the width bound propagates as \(12\cdot5^jM\), including intermediate child results. For the depth one may serialize the three types of child while running their copies in parallel. The merge adds \(O((q+2)^3)\) layers. Summation over a tree of height \(\log m\) with \(3^{\log m}\le m^2\) leaves gives polynomial depth. Each position and operation was specified independently of the ring values.
\end{proof}

\section{A uniform compiler and a bounded verifier}\label{sec:compiler}

A polynomial in the number of table entries is too expensive if we pay it on the entire table. The proof separates preprocessing on a small table from work repeated across all the data.

\subsection{A short part of each block}

Retain only the first \(b_0=2^{16}K^{11}(6K^2)\) coordinates of each block for the recursion. For large \(p\) we have \(b_0\le\ell\), because \(K\le p^{1/64}\) and \(K b_0=O(p^{14/64})\). The root satisfies~\eqref{eq:room}. Put
\[
 D=K b_0,\qquad F=2^{p-K^2-D}.
\]
Fix all remaining coordinates except the suffix already included in the term index. Each of the \(F\) fixings gives a table on \(D\) bits. The same omissions work for all fixings, all rows and all guesses. The original witness still stores tables omitting \emph{full} blocks of length \(\ell\).

The product \(F2^D\) is exactly \(2^{p-K^2}\). Moreover \(D=o(p)\), so for each fixed \(d\),
\[
 (2^D)^d\ \le\ 2^{p-K^2}
\]
eventually. We can afford to generate an index list of length \(2^D\) and spend polynomial time in its length a constant number of times per run. Paying even a quadratic cost in \(2^D\) separately for each fixing would instead yield \(2^{p-K^2+D}\).

\begin{proposition}[Uniform evaluation]\label{prop:time}
Let \(B\) be two plus the length of the encoded metadata (unary width \(p\), unary table offset and circuit code) and the bit length of the tape length \(\abs w\). A deterministic multitape machine runs in time
\begin{equation}\label{eq:cost}
 \big(\abs w+2^{\max(0,p-K^2)}+1\big)\poly(B)
\end{equation}
on all encoded data. At sufficiently large widths, on a well-formed checker it decides~\eqref{eq:zero} for the tables unpacked from \emph{any} tape \(w\).
\end{proposition}

The distinction between \(B\) and \(\abs w\) is essential. A polynomial in the tape length would erase the hierarchy gap. We give the construction and cost proof next.

\subsection{Producing two lists in a common order}

The generator receives the width in unary and the short-table index list. It produces a list of symbolic factor requests grouped into products, and a layered arithmetic circuit whose inputs are those products in exactly that order. Both can be built before seeing the values of the factors. The time proof allows the two projections of this common program to run separately.

At a leaf, enumerate the pairs of term and visible subset used in the difference calculation. This enumeration specifies the input order. The circuit takes \(b\) layers for differences, \(b+1\) for grouping and summing, and \(b\) for inversion. At a split, generate the masks, selectors and orientations by the finite scans in Section~\ref{sec:recursion}. All prefix groups and target subsets use the same child descriptions. In particular, a term rejected by a mask keeps its place, with value zero. The child omission lists can therefore be computed before the masks are applied to particular values.

A merge has two jobs. On the arithmetic side, it copies or permutes the three child outputs into the order required by the ranked convolution, then runs the combining layers. On the request side, it translates each child read into one parent read, two parent reads for a correction product, or a masked product. An input key records the prefix group, the child type, the target subset or selector, and the child's own key. Each child also carries a bijection between output indices and paired points. Before combining we permute outputs by that point, so the two subset tables and the correction refer to the same tuple.

For a correction read, decode its left parent coordinates with \(D\) and its right parent coordinates with \(E\). Concatenate the two lists of factors. A failed mask on any required read sets the entire product to zero. In particular no key is deleted when a mask changes. Inductively the replies in key order therefore load precisely the intended child circuits, and the output bijections put the values at the points used in~\eqref{eq:correction}. This is why three child templates suffice for every group.

For \(M\) output points at a node, the combining circuit takes \(5M\) inputs and uses at most \(12M\) gate outputs in a layer. After the input permutation its depth is at most \((q+2)^2(2q+5)+4\), using the \(q+1\) elements of the selector universe. Allow one more layer for the permutation itself. At remaining height \(d\) the whole circuit has width at most \(12\cdot5^d M\). Its depth is polynomial in \(p\), since the depth recurrence adds the three child depths and polynomial overhead, and \(3^{\log K}\le K^2\). The program generating the circuit visits one node for each branch path. A stack of visits and merges takes at most \(2K^2\) transitions. Encoded size limits bound pushes even for malformed input. The size proofs ensure that these limits preserve every required intermediate result on valid widths.

\paragraph{Cost of the generator.}
Write \(N=2^D\). At a descendant with \(m\) words of \(b\) bits we have \(mb\le D\), \(a\le b\), and, at a split, \(q<b\). Thus each greedy scan, including pairwise comparisons against retained words and tests on all omission sets, costs a fixed polynomial in \(N+p\). In particular the orientation scan ranges over \emph{short} suffixes. A node can generate all its copies by looping over prefix groups and subsets. Even the list of all child points, with repetitions, has length at most \(5N\) for this node. By Lemma~\ref{lem:rec}, a completed child description has at most \(N\poly(p)\) entries, each of polynomial bit length in \(p\). Indices, omitted coordinates, operand addresses and products admit such encodings.

These bounds concern the actual data passed up the tree. A recurrence that only said each merge cost a polynomial in the time for its children would allow the degree of that polynomial to grow with the height. Instead each visit or merge has a fixed polynomial cost on the bounded records. There are fewer than \(2K^2+1\) such transitions. The resulting polynomial in \(p+N\) fits~\eqref{eq:cost} by the short-block estimate. A cutoff on stack entries and a fixed limit on the traversal implement this calculation even for malformed input. The size bounds above guarantee that no cutoff changes the calculation on valid data.

\subsection{Charging the tape operations}

\begin{lemma}[Batched reads]\label{lem:batch}
Given \(l\) table entries and \(j\) queries, all returned values in query order can be obtained in \((l+j+1)\poly(B)\) time if entry lengths, query lengths and \(\log(l+j+2)\) are polynomial in \(B\). Repetitions are allowed. Out-of-range indices return a fixed default.
\end{lemma}
\begin{proof}
Associate each table entry with its index. Attach the original position to each query and sort all records on the requested index, with data before queries at equal indices. A scan returns the most recent matching entry or the default. Sort answers on the saved position. Bottom-up merging on tapes takes logarithmically many passes, each with linear record count and polynomial cost per record. This is the list lookup bound of~\cite{frontier} in the form used here.
\end{proof}

A symbolic request identifies a term, a factor and the short coordinates. Substituting the row and fixing supplies the actual addresses. Pad each product to \(K\) slots. For \(u<F\), slot \(i<K\), key \(k<v\) among \(v\) products in a short table, and row \(r\), all numbered from zero, the offset is
\[
 ((rv+k)K+i)F+u.
\]
The fixing varies fastest. The verifier batches the four queries per slot, then combines the retrieved bits with constants, signs and input coordinates. The batched read theorem charges access to the witness tape, including address generation. Missing bits read as zero. A padded first slot contributes zero, other padded slots one. Since active products are nonempty, this convention zeros precisely the masked products without changing any active product.

Multiply at separations \(F,2F,4F,\ldots\) and keep the first slot of each completed product. The resulting address is \((rv+k)F+u\). The same low bits now select a fixing throughout the arithmetic circuit. Each layer evaluates all rows and fixings by batched indexed reads and local operations on bounded-width words. Finally, addition passes combine the outputs and the machine compares the residue with zero.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:time}]
The number \(v\) of input products in one short table is at most \(K^3 2^D\). For each row the number of slots is at most
\[
 vKF\le K^4\,2^D F=K^4\,2^{p-K^2}.
\]
Each address, sign, operation and residue has bit length polynomial in \(B\). To produce all addresses we enumerate the row, product, slot and fixing indices in the order just specified, copying the short descriptions by batched reads. This requires a constant number of scans and lookups with polynomial-time processing per record. Four more batches recover the requested bits. Lemma~\ref{lem:batch} charges the full tape even for a sparse set of queries.

In each circuit layer the same estimate applies, since the replicated width is at most \(12hK^3 2^D F\). There are polynomially many layers in \(p\), and a balanced sum of the final list takes a further \(O(p+\log(h+1))\) passes. Each pass has its own bound on the length of its output, so iteration adds costs. Checking the plan sizes before expansion keeps the same bound on raw data. For small exceptional widths one can give an arbitrary answer. On a valid checker the order invariant and the partition of the address bits give the sum in~\eqref{eq:zero}, once for every pair of row and address.
\end{proof}

\subsection{Closing the hierarchy argument}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix the polynomial \(s\) from Proposition~\ref{prop:exact}.
Write \(\lambda(n)\) for the binary length of \(n+1\). The verifier guesses exactly
\(T(n)=2^{\max(0,n-\lambda(n)^2)}\) bits. The circuit prefix has polynomial length. Each wire needs \(UK2^{p-\ell}\) bits, and there are polynomially many wires. This fits the guess for large \(n\), since \(\ell\) dominates \(K^2+\lambda(n)^2+O(\log n)\). Unused trailing bits can be filled with zeros. Also \(K^2=\Theta(p^{1/32})\) dominates \(\lambda(n)^2+O(\log n)\). Thus \(2^{p-K^2}\le T(n)\) eventually. With this guess length \(B\) is polynomial in \(n\), so~\eqref{eq:cost} and construction of the checker together take time at most \((T(n)+1)(n+2)^d\) for a fixed \(d\).

For every fixed \(d,e\), this last expression is eventually at most \(2^n/(n+1)^{e+1}\), since \(\lambda(n)^2\) dominates every fixed multiple of \(\log(n+2)\). To build the clock, compute the binary length of \(n+1\), subtract its square with truncation at zero, and double a unary string once per remaining unit. This takes \(T(n)\poly(n+2)\) time, including writing the string. Soundness of~\eqref{eq:zero} and completeness under the assumed containment imply agreement with \(A\) at all sufficiently large lengths. This contradicts the hierarchy disagreement of Section~\ref{sec:source}. Hence some \(H\in\NE\) lies outside \(\NC\). Lemma~\ref{lem:pad} now proves Theorem~\ref{thm:main}.
\end{proof}

\appendix
\section{Checking the formal result}\label{sec:check}

In \src{Front/Separation.lean}{\texttt{Front.Separation}}, the declaration \texttt{Front.nsubexp\_not\_subset\_nc1} uses the \src{Blocks/Delay.lean}{intersection of time classes} and the \src{Shared/Complexity/Definitions/CircuitClasses.lean}{nonuniform circuit definition}. The formal source~\cite{lean} fixes the versions of the dependencies. File links in this paper point to the proof revision. In that revision the final statement is
\begin{quote}\small
\texttt{theorem nsubexp\_not\_subset\_nc1} \(\colon\)\\
\hspace*{1em}\(\exists\) \texttt{L} \(\in\) \texttt{Delay.NSUBEXP}, \texttt{L} \(\notin\) \texttt{\_root\_.Complexity.NC 1}
\end{quote}
To reproduce the check, run \texttt{./scripts/check.sh} from the repository root with elan available. The script fetches the pinned Frontier revision, uses its Lake manifest and Lean 4.38.0-rc2 toolchain, and builds the modules imported by \src{Audit.lean}{\texttt{Audit.lean}}. That file uses the theorem at the displayed type without supplying hypotheses. The \src{audit/separation.txt}{recorded run} contains 926 axiom reports. The final declaration depends only on \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The check concerns the Lean declarations and their dependencies. The correspondence of the formal definitions with the intended complexity classes remains a matter for readers to inspect.

\clearpage
\paragraph{Reading the dependencies.}
The main declaration supplies the concrete traversal, time bound, output bound and final assembly to a chain of conditional implications. The files below record those implications and the constructions discharging their hypotheses. Links without a directory prefix refer to \texttt{Front}.

\begin{center}\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}p{.30\linewidth}p{.65\linewidth}@{}}
\hline
\textbf{Source file} & \textbf{Question to check}\\ \hline
\raggedright\blocks{Guard}, \blocks{Transfer} & Which earlier reports can constrain the first hard slice in Lemma~\ref{lem:pad}?\\
\front{Transfer} & In which direction do the two machine models compare?\\
\blocks{Main}, \front{Uniform} & Are the views and thresholds fixed before the wire in Lemmas~\ref{lem:omit} and~\ref{lem:wire}?\\
\front{Exact} & Which direction of the certificate equivalence uses the hypothesized containment?\\
\front{TableTransfer} & On which inputs does the time requirement apply?\\
\front{PairRank}, \front{RouteSpec} & Which orientation differences give the common omissions in Lemma~\ref{lem:rec}?\\
\front{CoreReads} & How are all the discarded coordinates restored in the sum?\\
\front{CompilerTransfer} & What ties the request order to the arithmetic inputs?\\
\front{VisitRoot} & Which local properties suffice at the root?\\
\front{Separation} & Which programs and bounds discharge those properties?\\ \hline
\end{tabular}
\end{center}

\par\begin{samepage}\paragraph{Provenance.}
The \src{upstream/README.md}{source notices} identify the imported Lean modules, their upstream revisions and the local port. OpenAI Codex agents worked in parallel on the proof, implementation and review, and drafted this exposition. Lean checked the formal proof. This preprint has not undergone peer review.\par\end{samepage}

\end{document}